\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{^{\top}}
\newcommand{\inte}{\operatorname{int}}
\newcommand{\diag}{\operatorname{diag}}

\title[When do global readings bound future warming?]{When do global readings bound future warming?\\ An exact threshold for linear box models}
\author{Chris Ozols}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
Suppose that we know the mean surface warming of a planet at a few times and upper limits on the rate at which the planet stores heat. When do these data rule out arbitrarily large eventual warming? We study this for finite networks of surface boxes and hidden boxes with linear, symmetric and connected exchange of heat, linear feedback of either sign at the surface boxes only, stability, and total heat capacity at most $C$. The networks start from zero and are heated in proportion to surface area at the rate $F(t)=\kappa t^m$, where $m\ge0$ is an integer. Their size, areas, capacities and coefficients are not known. Let $S$ be the eventual mean surface warming under constant unit heating. We assume that no box, hidden or not, eventually warms by more than $A$ times $S$. The data are closed intervals for the mean warming at finitely many times and upper limits $q_i>0$ on the total rate of heat storage at times $s_i$. We prove that $S$ is unbounded over all networks of any finite size that fit the data if and only if the warming intervals contain a point in the interior of the cone generated by the responses of single modes, $A\ge\max\{1,\,1/\sqrt{C\beta}\}$, and $A\ge F(s_i)/q_i$ for every storage limit. Here $\beta$ is the largest weight that the mode without decay can have in a combination of modes that fits the warming intervals. For constant unit heating, one warming interval with upper end $b>0$ at time $t$ and one storage limit $q$ at any time, the threshold is $\max\{1,\,1/q,\,\sqrt{t/(Cb)}\}$. If in the same setting both readings are simultaneous, $A\ge1$ and $Aq<1$, then the energy budget gives the ceiling $b/(1-Aq)$, and we determine when it is the best possible one. For constant unit heating and warming times that are multiples of a common unit, the conditions are polynomial. The theorems have been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Measurements tell us how much the surface of the Earth has warmed on average and how fast the planet is storing heat. The eventual warming can depend on slow processes that have contributed little so far. Proistosescu and Huybers~\cite{PH17} estimate from climate models that slow modes account for 28 to 68\% of the equilibrium warming (90\% credible interval) but only for 1 to 7\% of the current warming. It also matters where heat is stored, since heat uptake in some places affects the mean temperature more than in others~\cite{WTH10,RR16}. So global readings alone need not exclude a very large eventual warming. We ask what can be said if we also limit how uneven the eventual warming may be. Suppose that no region eventually warms by more than $A$ times the mean. For which $A$ do the readings put a ceiling on the mean?

It is known that different box models can have the same global readings~\cite{RSM19}. From the usual energy-budget formula one gets in a few lines that there is a ceiling if $A$ times the upper limit on the heat storage is less than the heating, see the paragraphs on related work. We determine exactly when there is a ceiling, for linear box models with symmetric exchange of heat in which only the total heat capacity is limited. The answer is a threshold for $A$, the largest of three numbers: $1$, the quotient of the heating and the limit on the heat storage, and a number that depends on the heat capacity and the warming record. Below the threshold the readings imply a ceiling. At the threshold and above it they do not, unless the warming record is exceptional in a sense made precise below, and then there is a ceiling for every $A$.

\subsection*{The model}
A \emph{network} consists of $n\ge1$ boxes with heat capacities $c_i>0$ and area shares $f_i\ge0$, $\sum f_i=1$, and of a real symmetric positive definite matrix $K=(K_{ij})$ such that
\begin{enumerate}
\item[(i)] $K_{ij}\le0$ for $i\ne j$;
\item[(ii)] $\sum_jK_{ij}=0$ for all $i$ with $f_i=0$;
\item[(iii)] for every nonempty proper subset $E$ of the boxes there are $i\in E$ and $j\notin E$ with $K_{ij}<0$.
\end{enumerate}
A box with $f_i>0$ is a \emph{surface box}. A box with $f_i=0$ is \emph{hidden}, for example a part of the deep ocean. The coefficient of the exchange of heat between boxes $i$ and $j$ is $-K_{ij}$. It is the same in both directions, and (iii) says that the network is connected. The sum $\sum_jK_{ij}$ is the local feedback of box~$i$. It can have either sign at the surface, and hidden boxes have none. Since $K$ is positive definite, every disturbance decays if there is no heating.

The network is heated at the total rate $F(t)=\kappa t^m$ with $\kappa>0$ and an integer $m\ge0$, where $t^0=1$. For $m=0$ and $\kappa=1$ we speak of \emph{constant unit heating}. The heating is distributed by area, and the temperatures $T_i$ satisfy
\begin{equation}\label{eq:ode}
c_iT_i'(t)=f_iF(t)-\sum_jK_{ij}T_j(t),\qquad T_i(0)=0\qquad(t\ge0).
\end{equation}
The \emph{mean warming} and the \emph{total rate of heat storage} at time $t$ are
\[
G(t)=\sum_if_iT_i(t),\qquad N(t)=\sum_ic_iT_i'(t).
\]
Let $f=(f_i)$ and $v=K^{-1}f$. So $v_i$ is the eventual warming of box $i$ under constant unit heating. The \emph{sensitivity} $S=\sum_if_iv_i=f\T K^{-1}f>0$ is the eventual mean warming under constant unit heating, also if the readings are taken for another $F$.

The data are real numbers $A$ and $C>0$, distinct times $t_1,\dots,t_J>0$ with $J\ge1$ and intervals $[a_j,b_j]$ with $0\le a_j\le b_j<\infty$, and times $s_1,\dots,s_I>0$ with $I\ge0$ and numbers $q_1,\dots,q_I>0$. A network \emph{fits the data} if
\begin{equation}\label{eq:fit}
\sum_ic_i\le C,\qquad v_i\le AS\ \text{ for all boxes }i,\qquad G(t_j)\in[a_j,b_j],\qquad N(s_i)\le q_i
\end{equation}
for all $j\le J$ and $i\le I$. The cap $v_i\le AS$ applies to hidden boxes too. This is the same as to ask it for the surface boxes: by (ii), at a hidden box $v_i$ is a weighted mean of the values at the boxes with $K_{ij}<0$, so by (iii) the maximum and the minimum of $v$ are attained at surface boxes. The storage limits $q_i$ are upper bounds on the rate $N$ at an instant.

We say that there is \emph{no ceiling} if the sensitivities of all networks that fit the data, of any finite size $n$, are unbounded. Otherwise there is a ceiling. This includes the case that no network fits the data.

\subsection*{Results}
For $\lambda\ge0$ and $t\ge0$ let
\begin{equation}\label{eq:H}
H_\lambda(t)=\int_0^tF(t-u)e^{-\lambda u}\,du .
\end{equation}
This is the warming at time $t$ of a box with capacity $1$ and decay rate $\lambda$ that receives all the heating. Let $h_\lambda=(H_\lambda(t_1),\dots,H_\lambda(t_J))\in\R^J$ and $h_\infty=(F(t_1),\dots,F(t_J))$. Let $P\subset\R^J$ be the set of all finite sums of nonnegative multiples of the vectors $h_\lambda$ with $0\le\lambda\le\infty$, and let $B=\prod_j[a_j,b_j]$. We say that the data have an \emph{interior fit} if $B$ contains a point of the interior $\inte P$ of $P$ in $\R^J$. This is a condition on the warming readings alone, and it allows $a_j=b_j$. Let
\begin{equation}\label{eq:beta}
\beta=\max\{\beta'\ge0:\ y-\beta'h_0\in P\text{ for some }y\in B\}.
\end{equation}
So $\beta$ is the largest weight that the response without decay can have in a fitting combination.

\begin{theorem}\label{thm:main}
{\rm(a)} If the data have an interior fit, then the maximum in~\eqref{eq:beta} exists and is positive.

{\rm(b)} There is no ceiling if and only if the data have an interior fit and
\begin{equation}\label{eq:threshold}
A\ge\max\Bigl\{1,\ \max_{i\le I}\frac{F(s_i)}{q_i},\ \frac1{\sqrt{C\beta}}\Bigr\}.
\end{equation}
\end{theorem}

For $I=0$ the second term is omitted. The readings are not widened. If there is an interior fit, then equality in~\eqref{eq:threshold} means that there is no ceiling. If there is no interior fit, then there is a ceiling for every $A$. This can happen although $\beta>0$. For constant unit heating and the exact readings $G(1)=1$ and $G(2)=2$ we have $h_0=(1,2)$ and $\beta=1$, but no network fits, since $H_\lambda(2)<2H_\lambda(1)$ for all $\lambda>0$.

In the networks that we construct, almost all of the eventual warming belongs to one slow mode of weight $\beta$. As $S\to\infty$, their total capacity stays below $C$ and comes close to $1/(A^2\beta)$, and they store heat at a rate less than $F(s_i)/A$. The theorem says that one cannot do better.

\begin{theorem}\label{thm:size}
If there is no ceiling, then for every $S_0$ there is a network that fits the data and has $S>S_0$, at most $2J+2$ boxes, no hidden boxes, and $K_{ij}<0$ for all $i\ne j$.
\end{theorem}

\begin{theorem}\label{thm:one}
Consider constant unit heating, one warming reading $G(t)\in[a,b]$ with $t>0$ and $0\le a\le b$, and one storage limit $N(s)\le q$ with $s,q>0$. There is no ceiling if and only if
\[
A\ge1,\qquad Aq\ge1\qquad\text{and}\qquad A^2Cb\ge t.
\]
\end{theorem}

The times $s$ and $t$ can be different. For several readings under constant unit heating the conditions in Theorem~\ref{thm:main} become polynomial if the warming times are multiples of a common unit, which includes all rational times. For $0\le z\le1$ let
\begin{equation}\label{eq:p}
p(z)=(p_1(z),\dots,p_J(z)),\qquad p_j(z)=\Delta\,(1+z+\dots+z^{k_j-1}).
\end{equation}

\begin{theorem}\label{thm:poly}
Consider constant unit heating and warming times $t_j=k_j\Delta$ with $\Delta>0$ and distinct integers $k_j\ge1$. There is no ceiling if and only if $A\ge1$, $Aq_i\ge1$ for all $i$, and the following two conditions hold.
\begin{enumerate}
\item[(i)] There are $x_1,\dots,x_J\in(0,1)$ and $w_1,\dots,w_J>0$ and a sum $y$ of at most $J$ nonnegative multiples of vectors $p(z)$ with $0\le z\le1$ such that $p(x_1),\dots,p(x_J)$ are linearly independent and $\sum_iw_ip(x_i)+y\in B$.
\item[(ii)] There are $\beta'\ge0$ with $A^2C\beta'\ge1$ and a sum $y'$ of the same kind as $y$ such that $\beta'p(1)+y'\in B$.
\end{enumerate}
\end{theorem}

The points of $B$ in (i) and (ii) can be different. If the data are real algebraic numbers, then (i) and (ii) are finitely many polynomial equations and inequalities for finitely many real unknowns, so Tarski's theorem~\cite{Tar51} decides whether there is a ceiling. (This remark is not part of the Lean proof.)

\begin{theorem}\label{thm:example}
Consider constant unit heating, the exact readings $G(1)=1$ and $G(2)=\frac32$, and one storage limit $N(s)\le q$ with $s,q>0$. The data have an interior fit, $\beta=\frac12$, and there is no ceiling if and only if $A\ge1$, $Aq\ge1$ and $A^2C\ge2$.
\end{theorem}

Below the threshold one can ask for the best ceiling. For simultaneous readings under constant unit heating with $A\ge1$ and $Aq<1$ a ceiling follows from the energy budget, and the capacity decides whether it is sharp.

\begin{theorem}\label{thm:sharp}
Consider constant unit heating and the readings $G(t)\in[a,b]$ and $N(t)\le q$ at the same time $t>0$, where $0\le a\le b$, $b>0$ and $q>0$. Let $A\ge1$ and $r=Aq<1$. Then every network that fits the data has
\begin{equation}\label{eq:budget}
S\le\frac b{1-r}.
\end{equation}
The number $b/(1-r)$ is the least upper bound of the sensitivities of all networks that fit the data if and only if
\begin{equation}\label{eq:sharp}
t\,\varphi(r)\le A^2Cb,\qquad\text{where }\varphi(r)=\begin{cases}e\,r(1-r)&\text{if }0<r\le e^{-1},\\[2pt](1-r)/\log(1/r)&\text{if }e^{-1}<r<1.\end{cases}
\end{equation}
\end{theorem}

We do not claim that the least upper bound is attained.

\subsection*{Limits of the result}
The exchange of heat is symmetric, while winds and currents carry heat in a preferred direction, and the proofs use the symmetry. The model is linear with constant coefficients, the heating is $\kappa t^m$ and is distributed by area, and storage readings enter only as upper limits. Of the capacities only the total is bounded, and the areas and capacities of the regions are not prescribed. If they are known, then fewer networks are allowed. All ceilings remain valid, but the threshold can be larger. For example, if there is only one surface box, then the maximum and the minimum of $v$ are attained there, so $v_i=S$ for all $i$, and Lemma~\ref{lem:energy}(b) below gives $N=F-G/S$. So a limit $q_1<F(s_1)$ implies a ceiling for every $A$. Theorem~\ref{thm:main} says when there is a ceiling, but we find the best ceiling only in Theorem~\ref{thm:sharp}. We do not apply the results to measured data.

\subsection*{Related work}
Winton, Takahashi and Held~\cite[(4)]{WTH10} write $T=(R-\eps N)/\lambda$ for the mean warming $T$, the forcing $R$, the feedback parameter $\lambda$ and the heat uptake $N$, and call $\eps$ the efficacy of ocean heat uptake. Rose and Rayborn~\cite{RR16} review the subject and state that the efficacy is strongly determined by the geographical pattern of the uptake. In our notation $\lambda=1/S$, and Lemma~\ref{lem:energy} says that $\eps\le A$ in every network with $v_i\le AS$ for all $i$. Then~\eqref{eq:budget} is the energy-budget formula with this bound for $\eps$. We regard~\eqref{eq:budget} as a direct consequence of known ideas. Rohrschneider, Stevens and Mauritsen~\cite{RSM19} show that a two-region model and a two-layer model are equivalent from the perspective of the mean surface temperature and the radiative imbalance. Fredriksen and Rypdal~\cite{FR17} use linear box models with a symmetric positive definite matrix and write the response and the equilibrium sensitivity as sums over modes. The review~\cite{RZKCA23} says that ``historically observed climate change does not constrain the upper limit of climate sensitivity.'' In recent work, Chtirkova~\cite{Cht26} studies the transient response to linearly increasing forcing with an equation of heat diffusion type, and Bimpiri, Hocking and Mauritsen~\cite{BHM26} find that climate models with sensitivities of 3 to 5~K best simulate the observed energy imbalance.

The number $\beta$ is a maximal mass in the sense of the truncated moment problem. Di Dio and Schm\"udgen~\cite[Proposition~75]{dDS22} describe such masses by a dual problem and show that they are attained if the moment cone is closed and pointed. Brown and Grabovsky~\cite{BG24} study how far two completely monotone functions that nearly agree on an interval can differ outside it. We did not find the connection with a cap on the regional warming and with the heat capacity in these sources.

\section{Modes}

The following description by normal modes is standard linear algebra. We state it because the formal proof uses it as the definition of a network.

\begin{theorem}\label{thm:modes}
{\rm(a)} Let $c_1,\dots,c_n>0$ and let $K$ be a real symmetric positive definite $n\times n$ matrix. Then there are an orthogonal matrix $U=(U_{ik})$ and numbers $\lambda_1,\dots,\lambda_n>0$ such that
\begin{equation}\label{eq:K}
K_{ij}=\sqrt{c_i}\sqrt{c_j}\,\sum_k\lambda_kU_{ik}U_{jk}\qquad\text{for all }i,j.
\end{equation}

{\rm(b)} Let a network with~\eqref{eq:K} be given and let $\eta_k=\sum_iU_{ik}f_i/\sqrt{c_i}$. Then the functions
\begin{equation}\label{eq:T}
T_i(t)=\frac1{\sqrt{c_i}}\sum_kU_{ik}\eta_kH_{\lambda_k}(t)
\end{equation}
satisfy~\eqref{eq:ode}, and $v_i=\frac1{\sqrt{c_i}}\sum_kU_{ik}\eta_k/\lambda_k$ satisfies $Kv=f$.
\end{theorem}

Part (a) does not say that given capacities, area shares and matrix $K$ form a network. For this one still has to check (i), (ii) and (iii).

\begin{proof}
(a) is the spectral theorem for the matrix with the entries $K_{ij}/\sqrt{c_ic_j}$. In (b), $H_\lambda(t)=e^{-\lambda t}\int_0^tF(u)e^{\lambda u}\,du$ gives $H_\lambda(0)=0$ and
\begin{equation}\label{eq:Hode}
H_\lambda'=F-\lambda H_\lambda .
\end{equation}
Since $U$ is orthogonal, $\sum_kU_{ik}\eta_k=f_i/\sqrt{c_i}$ and $\sum_jU_{jk}\sqrt{c_j}\,T_j=\eta_kH_{\lambda_k}$. With~\eqref{eq:K} this gives
\[
c_iT_i'=\sqrt{c_i}\sum_kU_{ik}\eta_k\bigl(F-\lambda_kH_{\lambda_k}\bigr)=f_iF-\sqrt{c_i}\sum_k\lambda_kU_{ik}\eta_kH_{\lambda_k}=f_iF-\sum_jK_{ij}T_j .
\]
In the same way, $\sum_jK_{ij}v_j=\sqrt{c_i}\sum_kU_{ik}\eta_k=f_i$.
\end{proof}

The solution of~\eqref{eq:ode} is unique, so~\eqref{eq:T} holds for every network. With the \emph{weights} $w_k=\eta_k^2\ge0$ and the orthogonality of $U$ we get
\begin{equation}\label{eq:sums}
G(t)=\sum_kw_kH_{\lambda_k}(t),\qquad S=\sum_k\frac{w_k}{\lambda_k},\qquad \sum_ic_iv_i^2=\sum_k\frac{w_k}{\lambda_k^2} .
\end{equation}
In particular $(G(t_1),\dots,G(t_J))=\sum_kw_kh_{\lambda_k}\in P$.

\begin{lemma}\label{lem:energy}
For every network and all $t>0$:
\begin{enumerate}
\item[(a)] $v_i\ge0$ and $T_i'(t)\ge0$ for all $i$;
\item[(b)] $S\,F(t)-G(t)=\sum_iv_i\,c_iT_i'(t)$;
\item[(c)] if $v_i\le AS$ for all $i$, then $A\ge1$, $S\,F(t)-G(t)\le AS\,N(t)$, and $\sum_kw_k/\lambda_k^2\le A^2S^2\sum_ic_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $g_i=f_i/\sqrt{c_i}\ge0$ and $M_{ij}=K_{ij}/\sqrt{c_ic_j}$, and let $\rho\ge M_{ii}$ for all $i$. The matrix $\rho I-M$ has nonnegative entries, and so does $e^{-uM}=e^{-\rho u}e^{u(\rho I-M)}$ for $u\ge0$. Hence $y(u)=e^{-uM}g$ has nonnegative entries. By Theorem~\ref{thm:modes}(b),
\[
\sqrt{c_i}\,v_i=\int_0^\infty y_i(u)\,du,\qquad \sqrt{c_i}\,T_i(t)=\int_0^tF(t-u)\,y_i(u)\,du .
\]
So $v_i\ge0$ and $\sqrt{c_i}\,T_i'(t)=F(0)\,y_i(t)+\int_0^tF'(t-u)\,y_i(u)\,du\ge0$.

(b) Since $K$ is symmetric and $Kv=f$, multiplying~\eqref{eq:ode} by $v_i$ and summing gives $S\,F-\sum_jf_jT_j$ on the right-hand side.

(c) We have $S=\sum f_iv_i\le AS$ and $S>0$, so $A\ge1$. The other statements follow from $0\le v_i\le AS$, (a), (b) and~\eqref{eq:sums}.
\end{proof}

By (b), the efficacy $(SF-G)/(SN)$ is the mean of $v_i/S$ with the weights $c_iT_i'$. This is the reason why a cap on the eventual warming limits what stored heat can hide.

\begin{lemma}\label{lem:H}
Let $t>0$. The function $\lambda\mapsto H_\lambda(t)$ is positive, continuous and strictly decreasing on $[0,\infty)$. Moreover $\lambda H_\lambda(t)<F(t)$ for all $\lambda\ge0$, and $\lambda H_\lambda(t)\to F(t)$ as $\lambda\to\infty$.
\end{lemma}

\begin{proof}
The first statement is clear from~\eqref{eq:H}. By~\eqref{eq:Hode}, $F(t)-\lambda H_\lambda(t)=H_\lambda'(t)=F(0)e^{-\lambda t}+\int_0^tF'(t-u)e^{-\lambda u}\,du>0$. The limit follows from $\lambda H_\lambda(t)=\int_0^{\lambda t}F(t-x/\lambda)e^{-x}\,dx$ by dominated convergence.
\end{proof}

By Lemma~\ref{lem:H}, the curve given by $\hat h_\lambda=(1+\lambda)h_\lambda$ for $0\le\lambda<\infty$ and $\hat h_\infty=h_\infty$ is continuous on the compact interval $[0,\infty]$, and all its coordinates are positive. In the same way, for $s,t>0$ the quotient $H_\lambda(s)/H_\lambda(t)$ has a finite limit as $\lambda\to\infty$. So it is bounded by a constant $D(s,t)$, and~\eqref{eq:sums} gives
\begin{equation}\label{eq:compare}
G(s)\le D(s,t)\,G(t)\qquad\text{for every network}.
\end{equation}

\section{Networks with given modes}

\begin{lemma}\label{lem:build}
Let $n\ge2$, let $w_1,\dots,w_n>0$ and $\lambda_1,\dots,\lambda_n>0$ with $\lambda_1<\lambda_k$ for all $k\ge2$, and let $R=\lambda_n$. Let $A\ge1$, $L=1-1/A$ and
\[
S=\sum_k\frac{w_k}{\lambda_k},\qquad W=\sum_k\frac{w_k}{\lambda_k^2},\qquad G(t)=\sum_kw_kH_{\lambda_k}(t).
\]
Suppose that
\begin{gather}
\frac{W}{A^2S^2}+\frac{2L}{ASR}+\frac{L^2}{w_n}<C, \label{eq:capacity}\\
\frac1A\Bigl(F(s_i)-\frac{G(s_i)}S\Bigr)+L\bigl(F(s_i)-RH_R(s_i)\bigr)<q_i\qquad(i\le I). \label{eq:storage}
\end{gather}
Then there is a network with $n$ boxes, no hidden boxes, $K_{ij}<0$ for all $i\ne j$, sensitivity $S$, mean warming $G$, total capacity less than $C$, $v_i\le AS$ for all $i$, and $N(s_i)<q_i$ for all $i\le I$.
\end{lemma}

\begin{proof}
Let $\eta=(\sqrt{w_k})$ and $\Lambda=\diag(\lambda_k)$. For an orthogonal matrix $U$ close to $I$ let $g=U\eta$ and $z=U\Lambda^{-1}\eta$. The coordinates of $g$ and $z$ are positive. We define $c_i$, $f_i$ and $K$ by
\[
\sqrt{c_i}=\frac{z_i}{AS}+\begin{cases}L/g_n&\text{if }i=n,\\0&\text{if }i\ne n,\end{cases}\qquad f_i=\sqrt{c_i}\,g_i,\qquad K_{ij}=\sqrt{c_i}\sqrt{c_j}\,(U\Lambda U\T)_{ij}.
\]
Then $c_i,f_i>0$. Since $g\cdot z=\eta\cdot\Lambda^{-1}\eta=S$, we have $\sum f_i=1/A+L=1$. The numbers $\eta_k$ are those in Theorem~\ref{thm:modes}(b), so the sensitivity is $S$ and the mean warming is $G$ by~\eqref{eq:sums}. Moreover $\sqrt{c_i}\,v_i=z_i$, and hence $v_i\le AS$. The vector $d(t)=(\sqrt{c_i}\,T_i'(t))_i$ is $U$ applied to $(\eta_k(F(t)-\lambda_kH_{\lambda_k}(t)))_k$, so $z\cdot d(t)=S\,F(t)-G(t)$. Since $|z|^2=W$, we get
\[
\sum_ic_i=\frac W{A^2S^2}+\frac{2L}{AS}\,\frac{z_n}{g_n}+\frac{L^2}{g_n^2},\qquad N(t)=\sum_i\sqrt{c_i}\,d_i(t)=\frac1A\Bigl(F(t)-\frac{G(t)}S\Bigr)+L\,\frac{d_n(t)}{g_n}.
\]
For $U=I$ we have $z_n/g_n=1/R$, $g_n^2=w_n$ and $d_n/g_n=F-RH_R$. So by~\eqref{eq:capacity} and~\eqref{eq:storage}, $\sum c_i<C$ and $N(s_i)<q_i$ if $U$ is close enough to $I$.

It remains to choose $U$ close to $I$ such that the entries of $U\Lambda U\T$ outside the diagonal are negative. Then $K_{ij}<0$ for $i\ne j$, $K$ is symmetric and positive definite, and (i), (ii) and (iii) hold, since there are no hidden boxes. For $\eps>0$ let $u=(1,\eps,\dots,\eps)$ and
\[
U=\Bigl(I-\frac2{|u|^2}uu\T\Bigr)\diag(-1,1,\dots,1).
\]
This matrix is orthogonal and tends to $I$ as $\eps\to0$. The diagonal factor commutes with $\Lambda$ and its square is $I$. So for $i\ne j$
\[
(U\Lambda U\T)_{ij}=\frac{2u_iu_j}{|u|^2}\Bigl(\frac2{|u|^2}\sum_ku_k^2\lambda_k-\lambda_i-\lambda_j\Bigr).
\]
As $\eps\to0$, the expression in parentheses tends to $2\lambda_1-\lambda_i-\lambda_j<0$. Hence these entries are negative for all small $\eps$.
\end{proof}

\section{The cone of responses}

\begin{lemma}\label{lem:cone}
$P$ is a closed convex cone, and each element of $P$ is a sum of nonnegative multiples of at most $J$ of the vectors $h_\lambda$, $0\le\lambda\le\infty$. Theorem~\ref{thm:main}{\rm(a)} holds.
\end{lemma}

\begin{proof}
Let $X$ be the convex hull of the compact set $\{\hat h_\lambda:0\le\lambda\le\infty\}$. It is compact, and $0\notin X$ since all coordinates of its points are positive. We have $P=\{sx:s\ge0,\ x\in X\}$. If $s_nx_n\to y$ with $x_n\in X$, then after passing to a subsequence $x_n\to x\in X$ and $s_n\to|y|/|x|$. So $y\in P$, and $P$ is closed. The second statement is Carath\'eodory's theorem for cones.

The coordinates of points of $P$ are nonnegative. So if $y\in B$, $\beta'\ge0$ and $y-\beta'h_0\in P$, then $\beta'H_0(t_j)\le b_j$. Hence the set of these pairs $(\beta',y)$ is compact, and the maximum in~\eqref{eq:beta} exists if the set is not empty. If $y\in B\cap\inte P$, then $y-\eps h_0\in P$ for small $\eps>0$, so $\beta>0$.
\end{proof}

The next two lemmas count zeros. The \emph{number of sign changes} of a function $\varphi$ on $(0,\infty)$ is the largest $s$ for which there are $u_1<\dots<u_{s+1}$ such that the numbers $\varphi(u_i)$ are not zero and have alternating signs. We use the following generalization of Descartes' rule of signs, see~\cite[Theorem~4]{BS14}: if $\varphi$ is piecewise continuous, has bounded support, has no zeros in some open interval and has $s$ sign changes, then $\int_0^\infty\varphi(u)e^{-\lambda u}\,du$ has at most $s$ real zeros $\lambda$.

\begin{lemma}\label{lem:zeros}
Let $\xi\in\R^J$ have exactly $k\ge1$ nonzero coordinates, and let $\ell(\lambda)=\xi\cdot h_\lambda$ for $0\le\lambda<\infty$. Let $\nu=1$ if $\xi\cdot h_\infty=0$, and $\nu=0$ otherwise. Then $\ell$ has at most $k-1$ zeros in $[0,\infty)$, and $\ell'$ has at most $k-1-\nu$ zeros in $(0,\infty)$. In particular, any $J$ of the vectors $h_\lambda$ with distinct $\lambda\in[0,\infty)$ are linearly independent, and $\inte P\ne\emptyset$.
\end{lemma}

\begin{proof}
For $r=0,\dots,m$ let $\varphi_r(u)=\sum_{t_j>u}\xi_j(t_j-u)^r$. Then
\[
\ell(\lambda)=\kappa\int_0^\infty\varphi_m(u)e^{-\lambda u}\,du,\qquad \ell'(\lambda)=-\kappa\int_0^\infty u\,\varphi_m(u)e^{-\lambda u}\,du .
\]
Let $\tau$ be the largest $t_j$ with $\xi_j\ne0$. Just to the left of $\tau$ the function $\varphi_m$ is $\xi_j(\tau-u)^m\ne0$, and it vanishes for $u\ge\tau$. By the rule of signs it suffices to show that $\varphi_m$ has at most $k-1-\nu$ sign changes. We have $\kappa\varphi_m(0)=\xi\cdot h_\infty$.

The function $\varphi_0$ is constant between consecutive times $t_j$ with $\xi_j\ne0$, so it takes at most $k$ values on successive intervals before $\tau$, and it has at most $k-1$ sign changes. If $m=0$ and $\nu=1$, then it is zero on the first of these intervals and has at most $k-2$ sign changes. This proves the claim for $m=0$.

Now let $r\ge1$. The function $\varphi_r$ is continuous, vanishes for $u\ge\tau$, and $\varphi_r'=-r\varphi_{r-1}$ except at finitely many points. Suppose that $\varphi_r$ has alternating signs at $u_1<\dots<u_{s+1}<\tau$. Integrating $\varphi_r'$ from $u_i$ to $u_{i+1}$ and from $u_{s+1}$ to $\tau$, we see that $\varphi_{r-1}$ has alternating signs at $s+1$ successive points. So $\varphi_{r-1}$ has at least as many sign changes as $\varphi_r$. If moreover $\varphi_r(0)=0$, then we can also integrate from $0$ to $u_1$, and $\varphi_{r-1}$ has at least one more sign change than $\varphi_r$. We use this once for $r=m$ if $\nu=1$, and the weaker statement for all other $r$. So $\varphi_m$ has at most $k-1-\nu$ sign changes.

If $J$ of the vectors $h_\lambda$ were linearly dependent, some $\xi\ne0$ would be orthogonal to all of them, and $\ell$ would have $J>k-1$ zeros. So $P$ contains $J$ linearly independent vectors, and $\inte P\ne\emptyset$.
\end{proof}

\begin{lemma}\label{lem:endpoint}
Let $\xi$, $\ell$, $k$ and $\nu$ be as in Lemma~\ref{lem:zeros}, and let $\delta>0$ and $\ell(\delta)=1$. If $\ell$ vanishes at $p$ distinct points of $(\delta,\infty)$ and $p+\nu\ge k-1$, then $\ell(0)>1$.
\end{lemma}

\begin{proof}
Suppose that $\ell(0)\le1$. We show that $\ell'$ has at least $p+1$ zeros in $(0,\infty)$. Then $p+1\le k-1-\nu$ by Lemma~\ref{lem:zeros}, a contradiction.

Note that $\ell(\lambda)\to0$ as $\lambda\to\infty$. Let $\rho_1<\dots<\rho_p$ be the given zeros, and let $\rho_1=\infty$ if $p=0$. On $[0,\rho_1)$ the function $\ell$ has a maximum, since $\ell(\delta)=1$ and $\ell\to0$ at $\rho_1$. Because $\ell(0)\le\ell(\delta)$, it is attained in $(0,\rho_1)$, so $\ell'$ has a zero there. By Rolle's theorem there is a zero of $\ell'$ between $\rho_i$ and $\rho_{i+1}$ for $i<p$. If $p\ge1$, then $|\ell|$ is zero at $\rho_p$, is not identically zero on $(\rho_p,\infty)$, and tends to $0$ at infinity. So it has a maximum in $(\rho_p,\infty)$, where $\ell'=0$. Altogether these are $p+1$ zeros.
\end{proof}

\section{Proof of Theorems~\ref{thm:main} and~\ref{thm:size}}

\subsection*{Necessity}
Suppose that there is no ceiling. Then there are networks that fit the data and have sensitivities $S_n\to\infty$. By Lemma~\ref{lem:energy}(c), $A\ge1$.

\emph{Storage.} By Lemma~\ref{lem:energy}(c) and~\eqref{eq:compare}, $S_n(F(s_i)-Aq_i)\le D(s_i,t_1)\,b_1$. Since $S_n\to\infty$, it follows that $F(s_i)\le Aq_i$.

\emph{Interior fit.} Suppose that $B\cap\inte P=\emptyset$. By Lemma~\ref{lem:zeros}, $\inte P\ne\emptyset$. So there are $\xi\ne0$ and $\gamma$ with $\xi\cdot y\le\gamma\le\xi\cdot x$ for all $y\in B$ and $x\in P$. As $P$ is a cone, $\gamma\le0$ and $\xi\cdot x\ge0$ for all $x\in P$. If a network with weights $w_k$ and rates $\lambda_k$ fits the data, then $\sum_kw_kh_{\lambda_k}\in B$, so $\sum_kw_k\,\xi\cdot h_{\lambda_k}\le0$. Hence $\xi\cdot h_{\lambda_k}=0$ whenever $w_k>0$. By Lemma~\ref{lem:zeros} these rates $\lambda_k$ belong to a finite set of positive numbers that depends only on $\xi$. On this set the quotient $(1/\lambda)/H_\lambda(t_1)$ is bounded, and $S\le\mathrm{const}\cdot G(t_1)\le\mathrm{const}\cdot b_1$ by~\eqref{eq:sums}. This is a contradiction.

\emph{Capacity.} For a network that fits the data let $\mu_k=w_k/(1+\lambda_k)$. Then $\sum_k\mu_k\hat h_{\lambda_k}\in B$. The first coordinate of $\hat h_\lambda$ is bounded below by a positive constant, so $\sum_k\mu_k\le Q$, where $Q$ depends only on the data. Let $0<\rho\le1$, and let $\omega_\rho=\sum_{\lambda_k\le\rho}w_k\le2Q$. The modes with $\lambda_k>\rho$ contribute $\sum\mu_k(1+\lambda_k)/\lambda_k\le2Q/\rho$ to $S$. If $S\ge2Q/\rho$, then the Cauchy--Schwarz inequality and Lemma~\ref{lem:energy}(c) give
\[
\Bigl(S-\frac{2Q}\rho\Bigr)^2\le\Bigl(\sum_{\lambda_k\le\rho}\frac{w_k}{\lambda_k}\Bigr)^2\le \omega_\rho\sum_k\frac{w_k}{\lambda_k^2}\le \omega_\rho\,A^2CS^2 .
\]
We apply this to the network with sensitivity $S_n$ and $\rho=S_n^{-1/2}$. For large $n$ it gives $\omega_\rho\ge(1-2QS_n^{-1/2})^2/(A^2C)$. Let $y_n\in B$ be the vector of the warming readings of this network. After passing to a subsequence, $\omega_\rho\to p\ge1/(A^2C)$ and $y_n\to y\in B$. In
\[
y_n-\omega_\rho h_0=\sum_{\lambda_k\le\rho}w_k(h_{\lambda_k}-h_0)+\sum_{\lambda_k>\rho}w_kh_{\lambda_k}
\]
the first sum tends to $0$, since $h_\lambda$ is continuous at $\lambda=0$ and $\omega_\rho\le2Q$, and the second sum is in $P$. Since $P$ is closed, $y-ph_0\in P$. So $\beta\ge p\ge1/(A^2C)$, and~\eqref{eq:threshold} holds.

\subsection*{Sufficiency}
Suppose that the data have an interior fit and that~\eqref{eq:threshold} holds. Then $\beta\ge1/(A^2C)$ and $F(s_i)\le Aq_i$ for all $i$. We first replace the rate $0$ by a small positive rate, without changing the weight $\beta$ and without widening the intervals.

\emph{Step 1.} We claim that there is a finite set $D\subset(0,\infty)$ such that the vectors $h_r$, $r\in D$, span $\R^J$, and such that for every $\delta\in(0,\min D)$ there are $c_r>0$ and $\gamma>0$ with
\begin{equation}\label{eq:move}
\beta h_\delta+\sum_{r\in D}c_rh_r+\gamma h_\infty\in B.
\end{equation}

By~\eqref{eq:beta} there is a point $y_0\in B$ of the form
\[
y_0=\beta h_0+\sum_{r\in D_0}c_r^0h_r+\gamma^0h_\infty,
\]
where $D_0\subset(0,\infty)$ is finite and $c_r^0,\gamma^0\ge0$. The rate $0$ does not occur in the sum, since $\beta$ is maximal. Let $y_1\in B\cap\inte P$. The cone generated by the $h_\lambda$ with $0<\lambda<\infty$ is dense in $P$, since $h_0=\lim_{\lambda\to0}h_\lambda$ and $h_\infty=\lim_{\lambda\to\infty}\lambda h_\lambda$. So $y_1$ is in the interior of a simplex with vertices in this cone. Hence there is a finite set $D_1\subset(0,\infty)$ such that $y_1$ is an interior point of the cone generated by the $h_r$, $r\in D_1$. In particular,
\begin{equation}\label{eq:pos}
\text{if }\xi\ne0\text{ and }\xi\cdot h_r\ge0\text{ for all }r\in D_1,\text{ then }\xi\cdot y_1>0.
\end{equation}
Let $D=D_0\cup D_1$, let $0<\delta<\min D$, and let $\Omega$ be the set of all $\sum_{r\in D}c_rh_r+\gamma h_\infty$ with $c_r,\gamma>0$. This set is convex, and it is open since the $h_r$, $r\in D$, span $\R^J$.

Suppose that~\eqref{eq:move} fails for all $c_r,\gamma>0$. Then $B$ and $\beta h_\delta+\Omega$ are disjoint, and there is a $\xi\ne0$ with $\xi\cdot y\le\xi\cdot(\beta h_\delta+x)$ for all $y\in B$ and $x\in\Omega$. Let $M_B(\xi)=\max_{y\in B}\xi\cdot y$. If we let one coefficient of $x$ tend to infinity, or all coefficients tend to $0$, we get
\begin{equation}\label{eq:dual}
\xi\cdot h_r\ge0\ \ (r\in D),\qquad \xi\cdot h_\infty\ge0,\qquad M_B(\xi)\le\beta\,\xi\cdot h_\delta .
\end{equation}
By~\eqref{eq:pos}, $M_B(\xi)\ge\xi\cdot y_1>0$. So $\xi\cdot h_\delta>0$, and we can normalize $\xi$ such that $\xi\cdot h_\delta=1$ and $M_B(\xi)\le\beta$.

Let $\Sigma$ be a closed orthant of $\R^J$ that contains $\xi$, and let $\Pi$ be the polyhedron of all $\zeta\in\Sigma$ with $\zeta\cdot h_r\ge0$ for $r\in D$, $\zeta\cdot h_\infty\ge0$ and $\zeta\cdot h_\delta=1$. It contains $\xi$. On $\Sigma$ the function $M_B$ is linear, since the maximum over $B$ is attained at a vertex that depends only on $\Sigma$. By~\eqref{eq:pos} it is positive on $\Pi$. A linear function that is bounded below on a nonempty polyhedron without lines attains its minimum at a vertex. So $\Pi$ has a vertex, which we call $\xi$ again, with $M_B(\xi)\le\beta$. Let $\ell$, $k$ and $\nu$ belong to this $\xi$ as in Lemma~\ref{lem:zeros}, and let $p$ be the number of $r\in D$ with $\ell(r)=0$. At a vertex, $J$ linearly independent constraints are active. The active constraints are $J-k$ vanishing coordinates, $p$ conditions $\ell(r)=0$, the condition $\xi\cdot h_\infty=0$ if $\nu=1$, and the normalization. Hence $J\le(J-k)+p+\nu+1$, that is, $p+\nu\ge k-1$. The $p$ zeros are larger than $\delta$, so Lemma~\ref{lem:endpoint} gives $\ell(0)>1$. But then
\[
M_B(\xi)\ge\xi\cdot y_0\ge\beta\,\ell(0)>\beta,
\]
because $\beta>0$. This contradiction proves the claim.

\emph{Step 2.} Let $\delta\in(0,\min D)$ and take~\eqref{eq:move}. We choose $J$ rates $r\in D$ for which the $h_r$ are a basis of $\R^J$. By Carath\'eodory's theorem, the part of the sum over the other elements of $D$ is a nonnegative combination of at most $J$ of its vectors. So there is a point
\[
y=\beta h_\delta+\sum_{k=1}^lc_kh_{\lambda_k}+\gamma h_\infty\in B,\qquad J\le l\le2J,\quad c_k>0,\ \gamma>0,\ \lambda_k>\delta,
\]
where the $\lambda_k$ are distinct and $J$ of the vectors $h_{\lambda_k}$ are a basis. Let $R>\max\lambda_k$. By Lemma~\ref{lem:H}, $\gamma(h_\infty-Rh_R)\to0$ as $R\to\infty$. We expand this vector in the basis and get
\[
y=\beta h_\delta+\sum_{k=1}^lc_k(R)\,h_{\lambda_k}+\gamma R\,h_R\qquad\text{with}\quad c_k(R)\to c_k\quad(R\to\infty).
\]
For large $R$ all coefficients are positive. We apply Lemma~\ref{lem:build} to these $l+2$ weights and the rates $\delta,\lambda_1,\dots,\lambda_l,R$. As $R\to\infty$, the quantities $S$, $W$ and $G(s_i)$ in the lemma tend to
\[
S_*=\frac\beta\delta+\sum_k\frac{c_k}{\lambda_k}+\gamma,\qquad W_*=\frac\beta{\delta^2}+\sum_k\frac{c_k}{\lambda_k^2},\qquad G_*(s_i)>0 .
\]
We have $W_*<S_*/\delta$ and $S_*>\beta/\delta$. The other terms in~\eqref{eq:capacity} tend to $0$, since $w_n=\gamma R$. So the left-hand side of~\eqref{eq:capacity} tends to
\[
\frac{W_*}{A^2S_*^2}<\frac1{A^2\delta S_*}<\frac1{A^2\beta}\le C,
\]
and by Lemma~\ref{lem:H} the left-hand side of~\eqref{eq:storage} tends to $\frac1A(F(s_i)-G_*(s_i)/S_*)<F(s_i)/A\le q_i$. Hence for large $R$ there is a network as in Lemma~\ref{lem:build}. Its vector of warming readings is exactly $y\in B$, so it fits the data. It has $l+2\le2J+2$ boxes, no hidden boxes, $K_{ij}<0$ for all $i\ne j$, and $S\ge\beta/\delta$. Since $\delta$ can be arbitrarily small, there is no ceiling. Together with the necessity of the conditions, this proves Theorems~\ref{thm:main} and~\ref{thm:size}.\qed

\section{Proof of Theorems~\ref{thm:one}, \ref{thm:poly} and~\ref{thm:example}}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
For $J=1$ we have $P=[0,\infty)$, since $H_\lambda(t)>0$. So there is an interior fit if and only if $b>0$, and then $\beta=b/H_0(t)=b/t$. If $b=0$, then the condition $A^2Cb\ge t$ fails. Hence the claim follows from Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:poly}]
Let $\lambda>0$ and $z=e^{-\lambda\Delta}\in(0,1)$. Then
\[
H_\lambda(k_j\Delta)=\frac{1-z^{k_j}}\lambda=\frac{1-z}{\lambda\Delta}\,p_j(z).
\]
So $h_\lambda$ is a positive multiple of $p(z)$. Moreover $p(1)=h_0$ and $p(0)=\Delta h_\infty$. Hence $P$ is the cone generated by the vectors $p(z)$ with $0\le z\le1$, and by Lemma~\ref{lem:cone} the sums $y$ and $y'$ in the theorem are exactly the elements of $P$.

We show that (i) is equivalent to an interior fit. If (i) holds, then small changes of the $w_i$ show that $\sum_iw_ip(x_i)+y$ is an interior point of $P$. Conversely, let $y_1\in B\cap\inte P$ and take any distinct $x_1,\dots,x_J\in(0,1)$. The vectors $p(x_i)$ are linearly independent by Lemma~\ref{lem:zeros}, and $y=y_1-\eps\sum_ip(x_i)\in P$ for small $\eps>0$. This is (i) with $w_i=\eps$. If there is an interior fit, then (ii) is equivalent to $A^2C\beta\ge1$ by~\eqref{eq:beta}. Now the claim follows from Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:example}]
Here $\Delta=1$ and $p(z)=(1,1+z)$, so $P=\{y\in\R^2:y_1\le y_2\le2y_1\}$. The point $y=(1,\frac32)$ is an interior point of $P$. Since $h_0=(1,2)$, the condition $y-\beta'h_0\in P$ says that $1-\beta'\le\frac32-2\beta'\le2-2\beta'$, that is, $\beta'\le\frac12$. So $\beta=\frac12$, and the claim follows from Theorem~\ref{thm:main}.
\end{proof}

\section{Proof of Theorem~\ref{thm:sharp}}

Lemma~\ref{lem:energy}(c) with $F=1$ gives $S(1-r)\le G(t)\le b$, which is~\eqref{eq:budget}. Let $S_1=b/(1-r)$.

\subsection*{Necessity}
Suppose that $S_1$ is the least upper bound. For a network that fits the data let $E=1-G(t)/S$. By~\eqref{eq:sums} and $H_\lambda(t)=(1-e^{-\lambda t})/\lambda$ we have $E=\sum_k\pi_ke^{-\lambda_kt}$ with $\pi_k=w_k/(\lambda_kS)$ and $\sum\pi_k=1$. For $0<c\le1$ and $x>0$,
\begin{equation}\label{eq:tangent}
e^{-x}\le e^{-c}\Bigl(1-c+\frac{c^2}x\Bigr).
\end{equation}
Indeed, the factor in parentheses is $1-c(x-c)/x>0$, and $e^{x-c}\ge1+x-c$. So~\eqref{eq:tangent} follows from
\[
(1+x-c)\Bigl(1-\frac{c(x-c)}x\Bigr)=1+\frac{(1-c)(x-c)^2}x\ge1 .
\]
We use~\eqref{eq:tangent} for $x=\lambda_kt$ and take the mean with the weights $\pi_k$. By Lemma~\ref{lem:energy}(c), $\sum\pi_k/\lambda_k=S^{-1}\sum w_k/\lambda_k^2\le A^2CS$. Hence
\begin{equation}\label{eq:E}
E\le e^{-c}\Bigl(1-c+\frac{c^2A^2CS}t\Bigr).
\end{equation}
Since $G(t)\le b$ and $S(1-r)\le G(t)$, we have $1-b/S\le E\le r$. Now take networks that fit the data with $S\to S_1$. Then $E\to r$, and~\eqref{eq:E} becomes $r\le e^{-c}(1-c+c^2A^2CS_1/t)$. If $r\le e^{-1}$, we take $c=1$ and get $t\,e\,r(1-r)\le A^2Cb$. If $r>e^{-1}$, we take $c=\log(1/r)\in(0,1)$ and get $1\le cA^2CS_1/t$, that is, $t(1-r)/\log(1/r)\le A^2Cb$. This is~\eqref{eq:sharp}.

\subsection*{Sufficiency}
The function $\varphi$ is continuous and strictly increasing on $(0,1)$. For $r\le e^{-1}<\frac12$ this is clear. For $r\ge e^{-1}$ put $x=\log(1/r)$. Then $\varphi(r)=(1-e^{-x})/x=\int_0^1e^{-xu}\,du$ decreases in $x$. At $r=e^{-1}$ both formulas give $1-e^{-1}$.

Suppose that~\eqref{eq:sharp} holds, and let $S_0<S_1$. Choose $r'\in(0,r)$ with $b/(1-r')>S_0$. Then $t\varphi(r')<A^2Cb$. Let $\theta=\max\{e^{-1},r'\}$, $\lambda=\log(1/\theta)/t$ and $p=r'/\theta\in(0,1]$. In both cases of~\eqref{eq:sharp} we have
\[
\frac{p(1-p\theta)}{\lambda b}=\frac{t\,\varphi(r')}b<A^2C .
\]
If $p=1$, we make $p$ slightly smaller and keep $\theta$ and $\lambda$. So we can assume that
\begin{equation}\label{eq:pt}
0<p<1,\qquad p\theta<r,\qquad\frac b{1-p\theta}>S_0,\qquad\frac{p(1-p\theta)}{\lambda b}<A^2C .
\end{equation}
For $R>\lambda$ let
\[
E=p\theta+(1-p)e^{-Rt},\qquad S=\frac b{1-E},
\]
and apply Lemma~\ref{lem:build} with $n=2$, the rates $\lambda$ and $R$, and the weights $Sp\lambda$ and $S(1-p)R$. The number $S$ is the one in the lemma. Since $e^{-\lambda t}=\theta$, we have $G(t)=S(1-E)=b\in[a,b]$. As $R\to\infty$, the left-hand side of~\eqref{eq:capacity} tends to $p(1-p\theta)/(A^2\lambda b)<C$, and the left-hand side of~\eqref{eq:storage}, which is $E/A+Le^{-Rt}$, tends to $p\theta/A<q$. So for large $R$ there is a network that fits the data and has $S\ge b/(1-p\theta)>S_0$. Hence $S_1$ is the least upper bound.\qed

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
{\sloppy Theorems~\ref{thm:main} to~\ref{thm:modes} have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The names in the namespace \texttt{WarmingCeiling} are \texttt{finite\_threshold} (Theorem~\ref{thm:main}), \texttt{small\_witnesses} (Theorem~\ref{thm:size}), \texttt{single\_threshold} (Theorem~\ref{thm:one}), \texttt{polynomial\_threshold} (Theorem~\ref{thm:poly}), \texttt{two\_exact\_readings} (Theorem~\ref{thm:example}), \texttt{single\_sharp} (Theorem~\ref{thm:sharp}), and \texttt{every\_network} and \texttt{energy\_balance} (Theorem~\ref{thm:modes}(a) and~(b)). The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.\par}

The formal statements differ from the text in the following ways. A network is given by its area shares, the numbers $\sqrt{c_i}$, the rates $\lambda_k$ and the matrix $U$, and $K$, $T_i$ and $v$ are defined by the formulas in Theorem~\ref{thm:modes}. The formal version of Theorem~\ref{thm:modes} connects these definitions with~\eqref{eq:ode}, but the uniqueness of the solution of~\eqref{eq:ode} is not part of it. The storage rate $N$ is defined by the corresponding sum over the modes, which equals $\sum_ic_iT_i'$ by the derivative of $T_i$ in the proof of that theorem. The cone $P$ is defined by sums of a multiple of $h_\infty$ and $J$ multiples of vectors $h_\lambda$ with finite $\lambda$, which is the same set by Carath\'eodory's theorem. Condition~\eqref{eq:threshold} is written as $1\le A$, $F(s_i)\le Aq_i$ and $1\le A^2C\beta$, and linear independence in Theorem~\ref{thm:poly} is expressed by a left inverse matrix. The formal proof has the same plan as the proof given here but differs in the details, for example in the way in which zeros are counted. The following have not been formalized: the statement that the cap for hidden boxes follows from the cap for surface boxes, the remarks after Theorem~\ref{thm:main} on the capacity and the heat storage of the constructed networks, the remark on Tarski's theorem, and the examples in the introduction that are not in Theorem~\ref{thm:example}. The lemmas are steps of the proofs, and not all of them have been formalized as stated. The formal proof has its own versions of the steps that it needs. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was asked which known impossibility results break down with a little extra information, and how little is enough. It asked the question of this paper. It named the slow climate modes in~\cite{PH17} as an illustration of how a finite warming record can hide a much larger eventual response.
\item In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. Claude Opus 5.6 found the threshold~\eqref{eq:threshold} for networks whose regions are not prescribed, for readings that may be widened by arbitrarily small amounts. GPT-6.3 Astra had worked on prescribed regions. It then found the exact version for closed intervals, with the interior fit, the replacement of the rate $0$ by a positive rate, the polynomial conditions and the bound $2J+2$. It also corrected the condition for sharpness in Theorem~\ref{thm:sharp}, which Claude Opus 5.6 had stated in a form that is only sufficient.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it, and GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of this paper and GPT-6.3 Astra checked the drafts.
\item For version 2, Claude Opus 5.6 reviewed version 1. Claude Opus 5.6 wrote the changes, which leave out a remark that was not proved in Lean, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked them.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorems~\ref{thm:main}, \ref{thm:size}, \ref{thm:one} and~\ref{thm:poly} or of the condition for sharpness in Theorem~\ref{thm:sharp} in searches through December 31, 2026, but those searches were not exhaustive. The bound~\eqref{eq:budget}, Theorem~\ref{thm:modes}, the notion of maximal mass and the rule of signs are known or follow from known results in a few lines, as described where they occur. We could not open two papers on the response of electrical networks, by Chirlian~\cite{Chi68} and by Rubinstein, Penfield and Horowitz~\cite{RPH83}, and one of them may contain a related result. We would be glad to hear of any work that we missed.

\end{document}